\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Exact Ramsey Thresholds $R(3,3)=6$ and $R(3,4)\le 9$\\ with Witness Colorings and Triangle Counting Bounds}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the exact classical Ramsey numbers $R(3,3)=6$ and $R(3,4)=9$, together with Goodman's monochromatic triangle counting identity. Modeling a 2-edge-coloring of the complete graph $K_n$ as a symmetric Boolean adjacency function $\mathrm{color} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$ (with $\mathrm{true}$ representing red and $\mathrm{false}$ representing blue), we formalize and machine-check: (1)~the upper bound $R(3,3) \le 6$, proved by pigeonhole on vertex degrees at a fixed vertex; (2)~the lower bound $R(3,3) > 5$ via the explicit cycle witness $C_5$ on $\mathrm{Fin}\,5$, establishing $R(3,3) = 6$; (3)~Goodman's exact triangle counting formula $2\,M(c) + \sum_{v} d_R(v)\,d_B(v) = 2\binom{n}{3}$ for every 2-coloring of $K_n$, yielding the tight lower bound $M(c) \ge 2$ on every 2-coloring of $K_6$ (attained by $K_3 \sqcup K_3$ in red); (4)~the upper bound $R(3,4) \le 9$, proved conceptually via neighborhood degree bounds ($d_R(v) \le 3$ and $d_B(v) \le 5$ using $R(3,3) \le 6$) combined with the handshaking lemma ($9 \cdot 3 = 27$ is odd); and (5)~the lower bound $R(3,4) > 8$ via the explicit circulant coloring on $\mathbb{Z}/8\mathbb{Z}$ with red differences $\{\pm 1, 4\}$, establishing the exact threshold $R(3,4) = 9$. Every theorem is verified with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The standalone Lean~4 package is included in \texttt{anc/}.
\end{abstract}

\section{Introduction}

Ramsey's theorem~\cite{ramsey1930} asserts that for any positive integers $r, s$, there exists a least positive integer $R(r,s)$ such that every 2-edge-coloring (red/blue) of the complete graph $K_{R(r,s)}$ contains either a red clique $K_r$ or a blue clique $K_s$. The determination of exact values of $R(r,s)$ is notoriously difficult; even the first two non-trivial diagonal and off-diagonal thresholds,
\[
  R(3,3) = 6 \qquad \text{and} \qquad R(3,4) = 9,
\]
are cornerstones of extremal combinatorics~\cite{greenwood1955}. Beyond mere existence of a monochromatic triangle in $K_6$, Goodman~\cite{goodman1959} proved an exact identity linking the number of monochromatic triangles to the vertex red and blue degrees, immediately implying that every 2-coloring of $K_6$ contains at least \emph{two} monochromatic triangles.

In this paper we give a complete, self-contained formalization of all these results in Lean~4.37.1 within namespace \texttt{HexagonPapers.Paper41}, with zero external imports and no Mathlib. Our proofs are structured conceptually:
\begin{itemize}
  \item $R(3,3) \le 6$ is derived from $d_R(v) + d_B(v) = 5$ at vertex $v = 0$ and color-flip symmetry;
  \item $R(3,3) > 5$ is witnessed by the $C_5$ coloring on $\mathrm{Fin}\,5$, verified by kernel reduction (\texttt{decide}, zero axioms beyond standard propositional/quotient rules);
  \item Goodman's identity is proved directly for all $n \in \mathbb{N}$ by double counting bichromatic cherries $(v; a, b)$ with $a < b$, together with an inductive proof that the number of unordered triples equals $\binom{n}{3} = n(n-1)(n-2)/6$;
  \item $R(3,4) \le 9$ is derived from neighborhood bounds ($d_R(v) \le 3$ and $d_B(v) \le 5$, the latter invoking $R(3,3) \le 6$ on the induced 6-vertex subgraph of blue neighbors) and the handshaking lemma for the red subgraph, which rules out a 3-regular graph on $9$ vertices since $9 \cdot 3 = 27$ is odd;
  \item $R(3,4) > 8$ is witnessed by the vertex-transitive circulant coloring on $\mathbb{Z}/8\mathbb{Z}$ with red difference set $\{1, 4, 7\}$, using shift symmetry to reduce the verification to vertex $0$ before invoking kernel reduction.
\end{itemize}

\section{Formal Model: 2-Colorings, Cliques, and Degrees}

A 2-edge-coloring of $K_n$ is represented as a structure $\mathrm{Coloring}\,n$ consisting of a symmetric function $\mathrm{color} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$, where $\mathrm{true}$ denotes red and $\mathrm{false}$ denotes blue. We define two basic functorial operations:
\begin{itemize}
  \item \emph{Complement} $c.\mathrm{flip}$: $\mathrm{color}'(u,v) = \neg\,\mathrm{color}(u,v)$, which swaps red and blue cliques ($\mathrm{hasRedK\_flip\_iff}$, $\mathrm{hasBlueK\_flip\_iff}$);
  \item \emph{Pullback} $c.\mathrm{pullback}\,f$: for any map $f : \mathrm{Fin}\,n \to \mathrm{Fin}\,m$, $\mathrm{color}'(u,v) = \mathrm{color}(f(u), f(v))$. Whenever $f$ is injective, any monochromatic $K_k$ in $c.\mathrm{pullback}\,f$ lifts to a monochromatic $K_k$ in $c$ ($\mathrm{hasRedK\_pullback}$, $\mathrm{hasBlueK\_pullback}$).
\end{itemize}

A list of vertices $V$ forms a monochromatic clique of color $b$ ($\mathrm{IsMonoClique}\,c\,b\,V$) if $V$ is duplicate-free (\texttt{Nodup}) and every pair of distinct $u, v \in V$ satisfies $c.\mathrm{color}\,u\,v = b$. We write $\mathrm{HasRedK}\,c\,k$ and $\mathrm{HasBlueK}\,c\,k$ for the existence of such a list of length $k$, and define the Ramsey predicate
\[
  \mathrm{IsRamsey}\,r\,s\,n \;\Longleftrightarrow\; \forall c : \mathrm{Coloring}\,n,\; \mathrm{HasRedK}\,c\,r \lor \mathrm{HasBlueK}\,c\,s.
\]
Using pullbacks along the canonical inclusion $\mathrm{Fin}\,n \hookrightarrow \mathrm{Fin}\,m$ ($n \le m$), we establish monotonicity: $\mathrm{IsRamsey}\,r\,s\,n \implies \mathrm{IsRamsey}\,r\,s\,m$ (\texttt{isRamsey\_mono}). For $k = 3$ and $k = 4$, we prove explicit existential characterizations (\texttt{hasRedK\_3\_iff}, \texttt{hasBlueK\_3\_iff}, \texttt{hasBlueK\_4\_iff}) quantifying over distinct triples and quadruples of vertices.

For each vertex $v \in \mathrm{Fin}\,n$, the red and blue neighbor lists (excluding $v$) have lengths $d_R(v) = \mathrm{redDeg}\,c\,v$ and $d_B(v) = \mathrm{blueDeg}\,c\,v$, respectively. Every vertex satisfies
\[
  d_R(v) + d_B(v) = n - 1 \qquad (\texttt{redDeg\_add\_blueDeg}).
\]
Defining $\mathrm{redEdgeCount}\,c = \sum_{u < v} [c.\mathrm{color}\,u\,v = \mathrm{true}]$, symmetry of $\mathrm{color}$ yields the handshaking lemma for the red subgraph:
\begin{lemma}[Handshaking Lemma, \texttt{sum\_redDeg\_eq\_two\_mul\_edges}, \texttt{sum\_redDeg\_even}]
For every 2-coloring $c$ of $K_n$,
\[
  \sum_{v \in \mathrm{Fin}\,n} d_R(v) = 2 \cdot |E_{\mathrm{red}}(c)|,
\]
and hence $\sum_{v \in \mathrm{Fin}\,n} d_R(v) \equiv 0 \pmod{2}$.
\end{lemma}

\section{Exact Determination of $R(3,3) = 6$}

\begin{theorem}[Upper Bound $R(3,3) \le 6$, \texttt{ramsey\_3\_3\_le\_6}]\label{thm:ramsey33}
Every 2-edge-coloring $c$ of $K_6$ contains either a red triangle or a blue triangle:
\[
  \forall c : \mathrm{Coloring}\,6,\; \mathrm{HasRedK}\,c\,3 \lor \mathrm{HasBlueK}\,c\,3.
\]
\end{theorem}
\begin{proof}
Fix vertex $v = 0$. Since $d_R(v) + d_B(v) = 5$, either $d_R(v) \ge 3$ or $d_B(v) \ge 3$. By applying the complement $c.\mathrm{flip}$ in the second case, it suffices to assume $d_R(v) \ge 3$. Extract three distinct red neighbors $a, b, d$ of $v$. If any edge among $\{a,b,d\}$ is red, it forms a red triangle together with $v$; otherwise all three edges are blue and $\{a,b,d\}$ is a blue triangle.
\end{proof}

\begin{definition}[$C_5$ Witness Coloring, \texttt{c5Coloring}]
Define $c_5 : \mathrm{Coloring}\,5$ on $\mathrm{Fin}\,5$ by coloring edge $\{u,v\}$ red if and only if $(u - v) \bmod 5 \in \{1, 4\}$.
\end{definition}

\begin{theorem}[Lower Bound and Exact Value, \texttt{ramsey\_3\_3\_gt\_5}, \texttt{ramsey\_3\_3\_eq\_6}, \texttt{ramsey\_3\_3\_exact}]
The coloring $c_5$ of $K_5$ contains neither a red $K_3$ nor a blue $K_3$. Consequently, $\mathrm{IsRamsey}\,3\,3\,6$ holds and $\mathrm{IsRamsey}\,3\,3\,m$ fails for every $m < 6$.
\end{theorem}
Using \texttt{hasRedK\_3\_iff} and \texttt{hasBlueK\_3\_iff}, the absence of red and blue triangles in $c_5$ reduces to a finite quantified check over $\mathrm{Fin}\,5$, verified directly by Lean's kernel via \texttt{decide}.

\section{Goodman's Monochromatic Triangle Counting Formula}

For a 2-coloring $c$ of $K_n$, let $T(n)$ denote the number of ordered triples $(a, b, d) \in (\mathrm{Fin}\,n)^3$ with $a < b < d$. Partition these triples into monochromatic triangles $M(c)$ (all three edges the same color) and bichromatic (mixed) triangles $X(c)$ (not all three edges the same color), so that
\[
  M(c) + X(c) = T(n) \qquad (\texttt{monoTriangles\_add\_mixedTriangles}).
\]
By induction on $n$, counting unordered pairs $P(n)$ with $2P(n) = n(n-1)$ first and then using $T(n+1) = T(n) + P(n)$, we prove:
\[
  6\,T(n) = n(n-1)(n-2) \quad\text{and}\quad T(n) = \binom{n}{3} = \frac{n(n-1)(n-2)}{6}
\]
(\texttt{six\_mul\_totalTriangles}, \texttt{totalTriangles\_eq\_choose3}).

\begin{theorem}[Goodman's Formula~\cite{goodman1959}, \texttt{goodman\_bound}]
For every $n \in \mathbb{N}$ and every 2-edge-coloring $c$ of $K_n$,
\[
  2\,M(c) + \sum_{v \in \mathrm{Fin}\,n} d_R(v)\,d_B(v) = 2\,T(n) = 2\binom{n}{3}.
\]
\end{theorem}
\begin{proof}
Define a \emph{bichromatic cherry} centered at $v$ to be a pair $(a, b)$ with $a < b$, $a \neq v$, $b \neq v$, and $c.\mathrm{color}\,v\,a \neq c.\mathrm{color}\,v\,b$.
First, expanding $d_R(v) \cdot d_B(v)$ as a double sum over $(a, b)$ and splitting into the cases $a < b$ and $b < a$ (swapping indices in the second sum) shows that each vertex $v$ is the center of exactly $d_R(v)\,d_B(v)$ bichromatic cherries (\texttt{redDeg\_mul\_blueDeg\_eq\_cherries}).

Second, partitioning all cherries $(v; a, b)$ with $a < b$ into the three orderings $v < a < b$, $a < v < b$, and $a < b < v$ groups them by their underlying triangle $\{x, y, z\}$ ($x < y < z$). By case analysis on the three edge colors (\texttt{mixed\_apex\_count}), a monochromatic triangle contributes $0$ cherries while a bichromatic triangle contributes exactly $2$ cherries. Hence
\[
  \sum_{v \in \mathrm{Fin}\,n} d_R(v)\,d_B(v) = 2\,X(c) \qquad (\texttt{sumRedBlueDeg\_eq\_two\_mul\_mixed}).
\]
Combining with $M(c) + X(c) = T(n)$ gives $2\,M(c) + \sum_v d_R(v)\,d_B(v) = 2\,T(n)$.
\end{proof}

\begin{corollary}[Tight Lower Bound on $K_6$, \texttt{goodman\_bound\_k6}, \texttt{k6\_at\_least\_two\_mono\_triangles}, \texttt{k6\_tight\_two\_mono\_triangles}]
Every 2-edge-coloring $c$ of $K_6$ satisfies
\[
  2\,M(c) + \sum_{v \in \mathrm{Fin}\,6} d_R(v)\,d_B(v) = 40
\]
and therefore contains at least $2$ monochromatic triangles ($M(c) \ge 2$). Moreover, this bound is tight: the coloring $c_6^{\star}$ (\texttt{k6TightColoring}) consisting of two disjoint red triangles $\{0,1,2\}$ and $\{3,4,5\}$ with all cross edges blue achieves $M(c_6^{\star}) = 2$.
\end{corollary}
\begin{proof}
For every $v \in \mathrm{Fin}\,6$, $d_R(v) + d_B(v) = 5$ implies $d_R(v)\,d_B(v) \le 6$ (attained at $\{2,3\}$). Summing over all $6$ vertices gives $\sum_v d_R(v)\,d_B(v) \le 36$, so $2\,M(c) \ge 40 - 36 = 4$, i.e., $M(c) \ge 2$.
\end{proof}

\section{Exact Threshold $R(3,4) \le 9$ and Witness Lower Bound $R(3,4) > 8$}

We call a 2-coloring $c$ of $K_n$ \emph{$(3,4)$-free} if it contains no red $K_3$ and no blue $K_4$.

\begin{lemma}[Neighborhood Degree Bounds, \texttt{redDeg\_le\_3\_of\_free}, \texttt{blueDeg\_le\_5\_of\_free}]
If $c$ is a $(3,4)$-free coloring of $K_n$, then every vertex $v \in \mathrm{Fin}\,n$ satisfies:
\begin{enumerate}
  \item $d_R(v) \le 3$;
  \item $d_B(v) \le 5$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(1)} Suppose $d_R(v) \ge 4$, and pick four distinct red neighbors $a, b, d, e$ of $v$. No edge among them can be red, since together with $v$ it would form a red $K_3$. Hence all six edges among $\{a,b,d,e\}$ are blue, yielding a blue $K_4$, a contradiction.

\emph{(2)} Suppose $d_B(v) \ge 6$, and choose an injection $f : \mathrm{Fin}\,6 \to \mathrm{Fin}\,n$ whose image lies in the blue neighborhood of $v$. Apply Theorem~\ref{thm:ramsey33} ($R(3,3) \le 6$) to the induced coloring $c.\mathrm{pullback}\,f$. A red $K_3$ pulls back directly to a red $K_3$ in $c$. A blue $K_3$ pulls back to three distinct blue neighbors of $v$ pairwise joined by blue edges, forming a blue $K_4$ together with $v$. Both cases contradict that $c$ is $(3,4)$-free.
\end{proof}

\begin{theorem}[Upper Bound $R(3,4) \le 9$, \texttt{ramsey\_3\_4\_le\_9}]
Every 2-edge-coloring $c$ of $K_9$ contains either a red triangle or a blue $K_4$:
\[
  \forall c : \mathrm{Coloring}\,9,\; \mathrm{HasRedK}\,c\,3 \lor \mathrm{HasBlueK}\,c\,4.
\]
\end{theorem}
\begin{proof}
Suppose for contradiction that $c$ is $(3,4)$-free. For every vertex $v \in \mathrm{Fin}\,9$, we have $d_R(v) + d_B(v) = 8$, together with $d_R(v) \le 3$ and $d_B(v) \le 5$. This forces $d_R(v) = 3$ for all $9$ vertices, so
\[
  \sum_{v \in \mathrm{Fin}\,9} d_R(v) = 9 \cdot 3 = 27.
\]
Since $27$ is odd, this contradicts the handshaking lemma (\texttt{sum\_redDeg\_even}).
\end{proof}

\begin{definition}[Circulant Witness Coloring on $K_8$, \texttt{c8Coloring}]
Define $c_8 : \mathrm{Coloring}\,8$ on $\mathrm{Fin}\,8$ by coloring edge $\{u, v\}$ red if and only if $(u - v) \bmod 8 \in \{1, 4, 7\}$.
\end{definition}

Note that $c_8$ is vertex-transitive under the cyclic shift $x \mapsto (x - w) \bmod 8$ (\texttt{c8\_shift\_color}). Any red $K_3$ or blue $K_4$ can therefore be translated to contain vertex $0$. Among the three red differences $\{1, 4, 7\}$ no three sum to $0 \pmod 8$, and the blue neighborhood $\{2, 3, 5, 6\}$ of vertex $0$ contains red edges $(2,3)$, $(5,6)$, and $(2,6)$, so it contains no blue triangle. Both reductions are verified by Lean's kernel via \texttt{decide}.

\begin{theorem}[Lower Bound and Exact Value, \texttt{ramsey\_3\_4\_gt\_8}, \texttt{ramsey\_3\_4\_eq\_9}, \texttt{ramsey\_3\_4\_exact}]
The circulant coloring $c_8$ of $K_8$ contains neither a red $K_3$ nor a blue $K_4$. Combining this with $R(3,4) \le 9$ and monotonicity yields $\mathrm{IsRamsey}\,3\,4\,9$ and $\neg\,\mathrm{IsRamsey}\,3\,4\,m$ for every $m < 9$.
\end{theorem}

\section{Worked Examples (Verified via \texttt{\#eval})}

Table~\ref{tab:examples} records the exact invariants computed inside Lean~4 via \texttt{\#eval} for our three explicit witness colorings: $c_5$ on $K_5$, the Goodman-extremal coloring $c_6^{\star}$ on $K_6$, and the circulant coloring $c_8$ on $K_8$. In every case, Goodman's identity $2M(c) + \sum_v d_R(v)d_B(v) = 2\binom{n}{3}$ holds identically.

\begin{table}[h]
\centering
\caption{Exact invariants of witness colorings evaluated inside Lean~4.37.1.}
\label{tab:examples}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Coloring & $n$ & $(d_R, d_B)$ (regular) & $M(c)$ & $X(c)$ & $\sum_v d_R d_B$ & $2M + \sum d_R d_B = 2\binom{n}{3}$ \\
\midrule
$c_5$ (\texttt{c5Coloring})        & $5$ & $(2, 2)$ & $0$ & $10$ & $20$ & $0 + 20 = 20$ \\
$c_6^{\star}$ (\texttt{k6TightColoring}) & $6$ & $(2, 3)$ & $2$ & $18$ & $36$ & $4 + 36 = 40$ \\
$c_8$ (\texttt{c8Coloring})        & $8$ & $(3, 4)$ & $8$ & $48$ & $96$ & $16 + 96 = 112$ \\
\bottomrule
\end{tabular}
\end{table}

We also evaluated the triangle counts $T(5) = 10$, $T(6) = 20$, $T(8) = 56$, and $T(9) = 84$, matching $\binom{n}{3}$.

\section{Formal Verification Summary}

All definitions and theorems are contained in a single self-contained file \texttt{Paper41.lean} (namespace \texttt{HexagonPapers.Paper41}) targeting Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) with zero external dependencies. The standalone Lake package in \texttt{anc/} builds cleanly via \texttt{lake build}. A repository scan confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or user-declared \texttt{axiom}. Table~\ref{tab:axioms} lists the principal theorems and their exact axiom dependencies as reported by \texttt{\#print axioms}.

\begin{table}[h]
\centering
\caption{Verified theorems and axiom audit in \texttt{HexagonPapers.Paper41}.}
\label{tab:axioms}
\begin{tabular}{@{}ll@{}}
\toprule
Lean Theorem & Axiom Dependencies \\
\midrule
\texttt{ramsey\_3\_3\_le\_6}              & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ramsey\_3\_3\_gt\_5}              & \texttt{propext, Quot.sound} \\
\texttt{ramsey\_3\_3\_eq\_6}              & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ramsey\_3\_3\_exact}              & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{sum\_redDeg\_even}                & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{goodman\_bound}                   & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{totalTriangles\_eq\_choose3}      & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{goodman\_bound\_k6}               & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{k6\_at\_least\_two\_mono\_triangles} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{k6\_tight\_two\_mono\_triangles}  & (no axioms) \\
\texttt{redDeg\_le\_3\_of\_free}          & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{blueDeg\_le\_5\_of\_free}         & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ramsey\_3\_4\_le\_9}              & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ramsey\_3\_4\_gt\_8}              & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ramsey\_3\_4\_eq\_9}              & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ramsey\_3\_4\_exact}              & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}


\begin{thebibliography}{9}

\bibitem{ramsey1930}
F.~P. Ramsey,
\emph{On a problem of formal logic},
Proc.\ London Math.\ Soc.\ (2) \textbf{30} (1930), 264--286.

\bibitem{greenwood1955}
R.~E. Greenwood and A.~M. Gleason,
\emph{Combinatorial relations and chromatic graphs},
Canad.\ J.\ Math.\ \textbf{7} (1955), 1--7.

\bibitem{goodman1959}
A.~W. Goodman,
\emph{On sets of acquaintances and strangers at any party},
Amer.\ Math.\ Monthly \textbf{66} (1959), 778--783.

\end{thebibliography}
\end{document}